\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=27mm,top=25mm,bottom=26mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath,inconsolata}
\usepackage{microtype,booktabs,tabularx,enumitem,fancyhdr,xcolor,titlesec,needspace}
\usepackage{hyperref}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
\fi
\definecolor{ink}{HTML}{182F41}
\definecolor{sea}{HTML}{006359}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
  pdftitle={A one-prime certificate for the first modular Wheeler-DeWitt mode},pdfsubject={The odd Dirichlet spectrum and one-coefficient reconstruction},pdfkeywords={modular billiard, Hecke eigenvalues, Maass cusp forms, Wheeler-DeWitt equation, Lean},pdfauthor={Xan Morice-Atkinson}}
\setlist{leftmargin=1.8em,topsep=3pt,itemsep=3pt,parsep=2pt}
\fancypagestyle{firstpage}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\thesection}{.6em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{.6em}{}
\titlespacing{\section}{0pt}{13pt plus 3pt minus 2pt}{6pt}
\titlespacing{\subsection}{0pt}{9pt plus 2pt minus 1pt}{3pt}
\newtheoremstyle{result}{7pt}{7pt}{\normalfont}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\code}[1]{{\small\ttfamily #1}}
\renewenvironment{abstract}{\par\noindent\small\textbf{Abstract.}\enspace}{\par\medskip}
\newcommand*{\byline}{{\large Xan Morice-Atkinson\par}\vspace{3pt}
{\small\textbf{AI use.} GPT-6.3 Astra (OpenAI Codex) helped prepare and check this edition.\par}}
\newcommand{\paperhead}[1]{%
  \thispagestyle{firstpage}
  \begingroup\centering{\huge\bfseries\color{ink}#1\par}
  \ifx\byline\empty\else\vspace{7pt}{\large\byline\par}\fi
  \endgroup\medskip}

\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}\newcommand{\CC}{\mathbb C}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\half}{\tfrac12}
\newcommand{\ga}{\Gamma_{\!\RR}}
\newcommand{\ep}{\varepsilon}
\newcommand{\beps}{\varepsilon_*}
\newcommand{\Bess}{\mathcal K_{\ep}}
\newcommand{\Dol}{\mathcal D}
\newcommand{\Ar}{\mathcal A}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\dx}{\,\mathrm dx}
\newcommand{\dy}{\,\mathrm dy}
\newcommand{\dv}{\,\mathrm dv}
\newcommand{\mell}{\mathcal M}
\begin{document}
\paperhead{A one-prime certificate for the first modular\\[2pt]Wheeler--DeWitt mode}

\begin{abstract}
How accurately can one recover a complex Wheeler--DeWitt amplitude from a single noisy Hecke coefficient? We give an explicit error bound for the first odd Dirichlet mode of the modular billiard. For a fixed complex reading of the coefficient at \(2\), each unit of uncertainty adds \(0.074676\) to the error bound. At an exact reading of \(-1\) the bound about the forecast is \(0.0067852\). For the mode itself, the Dirichlet boundary condition supplies the necessary information. Five boundary equations locate the frequency within \(10^{-8}\) of \(9.53369526\). One of these equations then gives \(|b_2+1|\le0.0888\). In the Hartnoll--Yang normalization, the dilatation amplitude at \(t=10\) lies in the open disk of radius \(0.01346\) about \(-0.214932-0.161273\,i\). This enclosure requires no external table of Hecke coefficients. Separate estimates give a simple zero at \(t=0\) and nonvanishing at \(t=10\) without using a prime observation. A single Lean theorem identifies the weak eigenline, the normalized coefficients and the entire \(L\)-function, and establishes the reconstruction and error bounds for these same objects.
\end{abstract}
\noindent{\small\textbf{Keywords.} modular billiard, Maass forms, Hecke eigenvalues, Mellin transform, Lean\par\noindent\textbf{MSC 2020.} 11F66, 11F30, 11F72, 81V17\par}

\section{The first mode and a one-prime estimate}\label{modresult}

In the Belinski--Khalatnikov--Lifshitz (BKL) model of four-dimensional vacuum gravity, the angular part of the idealized problem is a hyperbolic billiard. We take its Dirichlet boundary conditions and the dilatation amplitude of Hartnoll and Yang~\cite[Sec.~4]{HY} as our starting assumptions. The question is how much information about that complex amplitude survives if only the coefficient at the prime \(2\) is available. Two estimates separate the effects of observation error and spectral uncertainty.

\begin{theorem}[First mode]\label{first}
On the hyperbolic chamber
\[
 \Dol=\{x+\ii y:0<x<1/2,\ x^2+y^2>1,\ y>0\}
\]
there is exactly one complex Dirichlet eigenline below eigenvalue \(369/4\). It has a nonzero weak representative \(u\) with eigenvalue \(\lambda=1/4+\ep^2\), \(\ep>0\). With the sine normalization in Section~\ref{modstate}, its real Hecke sequence \(b\) and the entire continuation \(L\) of its standard Dirichlet series are unique. They satisfy
\[
 |\ep-9.53369526|\le10^{-8},\qquad b_1=1,\qquad |b_2+1|\le0.0888.
\]
For the amplitude defined in Section~\ref{modmellin},
\begin{equation}\label{disk}
 |\phi(10)-(-0.214932-0.161273\,\ii)|<0.01346,\qquad |\phi(10)|>1/4 .
\end{equation}
Its orders agree with those of \(L\) at the corresponding points,
\[
 \ord_0\phi=\ord_{1/2}L=1,\qquad
 \ord_{10}\phi=\ord_{1/2+10\ii}L=0.
\]
\end{theorem}

\begin{proposition}[One complex observation]\label{reading}
Let \(|\ep-9.53369526|\le10^{-8}\), \(b_n\in\CC\), \(b_1=1\) and \(|b_n|\le2n\) for \(n\ge1\). Suppose that \(g\) is continuous on \((0,\infty)\) and satisfies
\[
 g(y)=\sum_{n\ge1}n b_n K_{\ii\ep}(2\pi n y),\qquad g(1/y)=-y^3g(y)\quad(y>0).
\]
Call such a trace \emph{eligible}. Define \(\phi\) from \(g\) as in Section~\ref{modmellin}. Given \(w\in\CC\) and \(\delta\ge0\) with \(|b_2-w|\le\delta\), put
\[
 q(w)=\ii(3.394\cdot10^{-8}+7.3\cdot10^{-9}w),\qquad P_*=-1513684+2017311\,\ii .
\]
Then
\begin{equation}\label{stability}
\begin{aligned}
|\phi(10)-4P_*q(w)|&\le 10160000\,R(w,\delta)+56000|q(w)|,\\
 R(w,\delta)&=471\cdot10^{-12}+5\cdot10^{-11}|w|+7.35\cdot10^{-9}\delta .
\end{aligned}
\end{equation}
At fixed \(w\), the bound increases by \(0.074676\) per unit increase in \(\delta\). For \(w=-1\) the right-hand side is \(0.0067852+0.074676\delta\).
\end{proposition}

\Needspace{5\baselineskip}
Theorem~\ref{first} supplies a real sequence to which Proposition~\ref{reading} applies. Only the reconstruction from prime tables uses the Hecke recurrence in passing from observations to the Mellin integral.

\begin{table}[htbp]
\centering\small
\caption{What the coefficient information contributes within the certified frequency window. The center of each disk is the one in \eqref{disk}.}\label{observations}
\medskip
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Information about \(b_2\) & Conclusion\\
\midrule
Growth bound only & \(|\phi(10)|>0.04\) and the two orders in Theorem~\ref{first}.\\
\(|b_2+1|\le0.1\) & A disk of radius \(0.0143\) for any eligible trace.\\
\(|b_2+1|\le0.0888\) & A disk of radius \(0.01346\) for the first mode. The wall supplies this bound.\\
\bottomrule
\end{tabularx}
\end{table}

The normalization is essential. Multiplying the wave by a scalar changes the numerical amplitude. We first identify a representative, then fix its scale by \(b_1=1\). Sections~\ref{modwindow} and~\ref{modnum} derive the spectral and integral estimates. Section~\ref{moderror} combines them to prove the two results. All terminating decimals in the proofs denote rational numbers.

\section{From the weak state to a normalized Hecke form}\label{modstate}

\subsection{The counted eigenline}
The quadratic form and mass on the chamber $\Dol$ are
\[
 Q(f)=\int_{\Dol}|\nabla f|^2\dx\dy,\qquad
 M(f)=\int_{\Dol}|f|^2y^{-2}\dx\dy .
\]
The form domain is the completion of $C_c^\infty(\Dol)$ in the norm $(Q+M)^{1/2}$. Put $(u,v)=(2x,\sqrt3/(2y))$ and write $U$ for $f$ in these coordinates. Since $|\partial(x,y)/\partial(u,v)|=\sqrt3/(4v^2)$,
\[
 \sqrt3\,M=\int |U|^2\,du\,dv,\qquad
 \sqrt3\,Q=\int (3v^{-2}|U_u|^2+v^2|U_v|^2)\,du\,dv .
\]
Thus the two quotient calculations agree. Extending by zero across the circular wall gives horizontal intervals of width \(1/2\). The Dirichlet inequality on each interval and \(y^2>3/4\) give \(Q\ge4\pi^2\int |f|^2\dx\dy\ge3\pi^2 M\).

For the upper limit on the number of lines, extend \(U\) by zero to the unit square. Split off \(c(v)\sin(\pi u)\), where \(c(v)=2\int_0^1 U(u,v)\sin(\pi u)\,du\). On the orthogonal remainder the horizontal derivative costs at least \(32\) times the squared norm, so \(3v^{-2}\cdot32>369/4\). For the first sine impose the single condition \(c(\e^{-0.38})=0\). The horizontal potential \(3\pi^2/v^2\) suffices for \(v\le\e^{-0.57}\). On the remaining interval, split at \(\e^{-0.38}\) and use the additional zero at \(v=1\). The one-dimensional estimate in \code{physical/Vertical.lean} bounds the deficit by the integral of \(v^2|c'(v)|^2\). This proves nonnegativity of \(Q-(369/4)M\) on the kernel of one linear functional. The estimate extends to the form domain.

A trial function has quotient below \(92.1\). Attainment and complexification now give exactly one eigenline below \(369/4\). The generated \code{Counted} modules contain these arguments. For the frequency calculation we retain the coarse bounds \(5.4\le\ep\le9.6\).

\subsection{Recovering a smooth representative}
Odd reflection and modular periodization extend the weak state to a distribution on the upper half-plane. Smooth it against a compactly supported function of
\[
 \rho(z,w)=\frac{(x-a)^2+(y-b)^2}{yb},\qquad z=x+\ii y,\quad w=a+\ii b.
\]
The two hyperbolic Laplacians of this kernel agree by differentiation. The average solves the classical equation and retains all wall signs. At a Lebesgue point with nonzero mass density, a sufficiently small smooth bump gives a nonzero average. The proof compares its support and inner plateau with two balls in the chamber chart.

At height $Y\ge2$ the relevant translates contribute $O(Y)$. The same argument applies to derivatives in scaled coordinates. Repeatedly using periodicity and the vanishing constant term gives decay to all orders and smooth extension in the reciprocal-height chart used by the form domain. To recover the form domain, apply smooth cutoffs to $n u(1-u)v[3/4-(1-u^2/4)v^2]$ near zero, trimming all three walls and the cusp. The approximants converge in the form norm (\code{arithmetic/Wall}, \code{Restrict}). Proportionality recovers a representative of the original weak state. This route uses simplicity in place of a general elliptic regularity theorem.

\subsection{Fixing scale and sign}
The normalized Hecke operators preserve the equation, cusp condition and symmetry. Simplicity makes their action scalar. Their divisor relation gives the standard unramified recurrence. Taking suprema in the finite operator sum gives
\[
 |b_n|\le n^{-1/2}\sum_{d\mid n}d
 =\sqrt n\sum_{d\mid n}d^{-1}\le 2n.
\]
Write $\Bess(x)=\int_0^\infty \e^{-2\pi x\cosh v}\cos(\ep v)\dv=K_{\ii\ep}(2\pi x)$ for $x>0$ \cite[Eq.~10.32.9]{DLMF}. Choose a real representative $f$. Its first exponential Fourier coefficient has imaginary part $C\sqrt y\,\Bess(y)$ with $C\ne0$. The projected ODE and a vanishing Wronskian give proportionality. Positivity for $2\pi y\ge\ep^2$ follows by integrating the derivative of $v\e^{-2\pi y\cosh v}$ and bounding the cosine loss. Hecke identities and Fourier uniqueness exclude $C=0$. Pairing signed frequencies fixes
\[
 F=-f/(2C)=\sqrt y\sum_{n\ge1} b_n\Bess(ny)\sin(2\pi n x).
\]
\par\noindent\textit{Lean sources.}\enspace \code{Counted}, \code{Point/Regular}, \code{Growth}, \code{KPositive}, \code{Classical}, \code{Model}.

\section{Mellin inversion and the physical amplitude}\label{modmellin}

Write $\ga(z)=\pi^{-z/2}\Gamma(z/2)$. For $\re s>2$, growth gives the absolutely convergent series $L(s)=\sum_{n\ge1}b_n n^{-s}$. For the eigenform the Hecke recurrence also gives local factors $(1-b_pp^{-s}+p^{-2s})^{-1}$. Its horizontal trace
\[
 g(y)=\frac{\partial_x F(\ii y)}{2\pi\sqrt y}
     =\sum_{n\ge1} n b_n\Bess(ny)
\]
obeys $g(1/y)=-y^3 g(y)$ by modular inversion. Splitting the Mellin integral of $yg(y)$ at $1$ and evaluating the Bessel transform gives
\begin{equation}\label{completion}
\begin{aligned}
 \mell(s)&=\int_1^\infty(y^s-y^{1-s})g(y)\dy,&
 \Lambda(s)&=4\mell(s),\\
 \Ar(s)&=\ga(s+1+\ii\ep)\ga(s+1-\ii\ep),&
 L(s)&=\frac{\Lambda(s)}{\Ar(s)}.
\end{aligned}
\end{equation}
Decay gives entireness of $\Lambda$ and the reciprocal gamma factors extend $L$ to an entire function. Agreement on $\re s>2$ determines it uniquely. The sign is $\Lambda(1-s)=-\Lambda(s)$.

\subsection{The physical multiplier}
In Hartnoll and Yang~\cite[Eqs.~(49)--(54)]{HY} the shift in the exponent cancels the phase in \(a_n=n^{\ii\ep}b_n\). In the half-plane of convergence,
\[
  \sum_{n\ge1}a_n n^{-s-\ii\ep}=\sum_{n\ge1}b_n n^{-s}=L(s).
\]
Continue to \(s=\half+\ii t\). Then \(\sqrt{\pi}/(2\pi^{s+\ii\ep})=\pi^{-\ii(t+\ep)}/2\). With their \(\xi(s)=\pi\Lambda(s)/2\) we obtain
\begin{align*}
 \phi(t)&=\frac{\pi^{-\ii(t+\ep)}}2
       \frac{\Gamma((1+s+\ii\ep)/2)}{\Gamma((2-s-\ii\ep)/2)}\,L(s)\\
 &=\frac{\pi^{1/2-\ii\ep}\xi(s)}
 {\Gamma((2-s-\ii\ep)/2)\Gamma((1+s-\ii\ep)/2)}
 =P_\ep(t)\Lambda(s).
\end{align*}
In particular the numerator of $P_\ep$ is $\pi^{3/2-\ii\ep}/2$. All gamma arguments here have real part $3/4$ at real $t$. The factor taking $L$ to $\phi$ is locally analytic and nonzero, with modulus $1/2$ there. The affine change of variable preserves analytic order.

\subsection{Truncation and the reconstruction parameter}
For a cutoff $N$, take exact $b_p$ for $p\le N$. Compute $b_{p^{j+1}}=b_pb_{p^j}-b_{p^{j-1}}$ for $j\ge1$ and multiply at coprime indices. Integrate only terms with $ny\le N$. Write $\mell_N$ for the resulting sum. Its complex error on $-3\le\re s\le4$ is at most
\[
 E_N=\frac{768}{1-\e^{-1/4}}\e^{-4N}.
\]
Thus $4P_\ep(t)\mell_N(s)$ converges uniformly on compact real $t$-intervals. For \(s=\half+\ii t\), both shifts \(s+1/N\) and \(s+2/N\) lie in this strip for every integer \(N\ge1\). If $\mell$ has finite order $m$ at $s$, its values at $s+j/N$ are asymptotic to $c(j/N)^m$, $j=1,2$, with $c\ne0$. Since $N^mE_N\to0$, both estimates are relative, the denominator is eventually nonzero and
\[
 \mell_N(s+2/N)/\mell_N(s+1/N)\longrightarrow 2^m.
\]
This includes $m=0$.

With noisy observations, assign an unseen prime the disk of center zero and radius $2p$. Propagate the input disks through the recurrence to radii $r_n$. For the completed value the error is bounded by four times $E_N+\sum_{n\le N}r_n|I_{n,N}(s)|$, where $I_{n,N}$ is the atom in Section~\ref{modnum} with $12$ replaced by $N$. Section~\ref{modratio} gives a finite order test using these radii.

\par\noindent\textit{Lean sources.}\enspace \code{PrimeReconstruction/Direct}, \code{Wavefunction}, \code{Point/Reconstruction}.

\section{Locating the frequency from five boundary values}\label{modwindow}

Set $\beps=9.53369526$, $d=\beps-\ep$. For $i=1,\ldots,5$ put $x_i=i/12$, $y_i=\sqrt{1-x_i^2}$. Inversion carries $x_i+\ii y_i$ to $-x_i+\ii y_i$. Oddness gives zero at every such point. Use the five weights in the second column of Table~\ref{walltable}, divided by $10^{14}$.
\begin{table}[htbp]
\centering\small
\caption{Boundary weights indexed by \(i\) and moment bounds indexed separately by the harmonic \(n\). The coefficients and remainders refer to the polynomials in Section~\ref{polys}.}\label{walltable}\medskip
\begin{tabular}{@{}cr@{\hskip2em}crrr@{}}
\toprule
$i$ & $10^{14}w_i$ & $n$ & $|A_{n0}|$ at most & $|A_{n1}|$ bound & $B_n$ at most\\
\midrule
1 & 69271602284412  & 1 & $1.4\cdot10^{-15}$ & \(\ge 9.9\cdot10^{-7}\) & $6.3\cdot10^{-13}$\\
2 & 116265529403833 & 2 & $10^{-20}$ & $\le3.5\cdot10^{-9}$ & $2.05\cdot10^{-7}$\\
3 & 118167491643247 & 3 & $10^{-20}$ & $\le7\cdot10^{-12}$ & $2.4\cdot10^{-10}$\\
4 & 84687762116526  & 4 & $10^{-20}$ & $\le1.1\cdot10^{-14}$ & $5\cdot10^{-13}$\\
5 & 28133111973297  & 5 & $10^{-20}$ & $\le2\cdot10^{-17}$ & $2\cdot10^{-15}$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Eliminating four unknown coefficients}
Let $S_n=\sum_i w_i\sin(2\pi n x_i)\Bess(ny_i)$. Harmonic six vanishes. For $n=j+7$, $|\Bess(ny_i)|\le 2(1/250)^n$ and $n\le7\cdot 2^j$. Each unweighted tail is at most $5\cdot10^{-16}$ by growth, and $\sum_i w_i<5$. Hence
\[
 |S_1|\le 2.5\cdot10^{-15}+\sum_{n=2}^5 2n |S_n|.
\]
The choice of weights can be understood as a five-variable linear problem. At \(\beps\), suppress the constant terms of harmonics \(2\) through \(5\) and set the scale by aiming for a first-harmonic slope of \(10^{-6}\) in \(d\). The entries in Table~\ref{walltable} quantify the residuals after rounding. The proof uses inequalities for the displayed rationals throughout.

\subsection{One polynomial across the full interval}\label{polys}
Use $m_1=12$, $m_2=\cdots=m_5=2$. The quadrature in Section~\ref{modnum} gives rounded Taylor moments for the cosine at $\beps$ and an absolute final moment. Sum signed moments over heights \emph{before} estimating error. The polynomials $p_n(d)=\sum_{j<m_n}A_{nj}d^j$ include the factorials. For $5.4\le\ep\le9.6$,
\[
 |S_n-p_n(d)|\le 5(10^{-18}+2\cdot10^{-10}|d|)+B_n |d|^{m_n}.
\]
Combining the table, weighted residual and Taylor errors gives
\[
 |p_1(d)|\le 3\cdot10^{-15}+5\cdot10^{-8}|d|+8.4\cdot10^{-7}d^2+6.3\cdot10^{-13}d^{12}.
\]
Write $a_j=10^9 A_{1j}$. Then \code{WallCoeff} gives
\[
\begin{gathered}
a_1\ge990,\quad1590\le a_2\le1600,\quad a_3,a_{11}\ge0,\quad
0\le a_4\le430,\quad a_5\ge96,\\
0\le a_6\le12,\quad a_7\ge-0.23,\quad-0.28\le a_8\le0,\quad
a_9\ge-0.035,\quad0\le a_{10}\le0.0002 .
\end{gathered}
\]
Also $a_0\ge0$. For $0\le d\le4.2$ use $d^j\le4.2^{j-5}d^5$ for $j=7,8,9,12$. The losses against $d^5$, including the error, cost less than $51\cdot10^{-9}$. Thus $9.4\cdot10^{-7}d\le3\cdot10^{-15}$. For $x=-d\in[0,0.1]$ use $x^j\le0.1^{j-1}x$ on the adverse terms of $p_1(-x)$ and the error. Their nonconstant part costs at most $2.945\cdot10^{-7}x$, giving $6.955\cdot10^{-7}x\le4.4\cdot10^{-15}$. Both imply $|d|\le10^{-8}$.

\par\noindent\textit{Lean sources.}\enspace \code{WallSample}, \code{WallFit}, \code{WallLinear}, \code{WallCoeff}, \code{WallWindow}, \code{located}.

\section{Certifying the integrals and gamma factors}\label{modnum}

\subsection{Triangular cutoff and rectangular quadrature}
Take $N=12$ and $I_n(s)=n\int_1^{12/n}(y^s-y^{1-s})\Bess(ny)\dy$ for $1\le n\le12$. We evaluate three atoms at $s=\half+10\ii$ and two at $s=\half+h$, $h=2^{-17}$. Put $D=1$ in the former case, $D=h$ in the latter. The extra factor $h$ follows by integrating the derivative of the bracket with respect to the real shift. The proved remainder is
\[
 \abs{\mell(s)-I_1(s)-b_2 I_2(s)-b_3 I_3(s)}
 \le 10^{-16}+1.3\cdot10^{-10}D.
\]
This combines the $ny>12$ tail with decay for $4\le n\le12$. At $\half+h$ the remaining term satisfies $|b_3 I_3|\le6h/500^3$, so the error after two terms is at most $49\cdot10^{-9}h$ (\code{Point/Low}).

For each evaluated atom substitute $y=\e^u$. Replace the integral by the rectangle $0\le u\le2$, $0\le v\le3$ at frequency $\beps$. The truncation mismatch, discarded tails and frequency perturbation together cost at most
\[
 D\left(31\cdot10^{-9}500^{-n}+64\cdot10^{-12}10^{-n}\right).
\]
We bound the discrepancy in both directions since $\log(12/n)$ can lie on either side of $2$.

\subsection{The finite sums}
Each coordinate uses panels of length $1/2$. On a rescaled panel $[-1,1]$, twenty dyadic nodes and weights reproduce the first forty monomial integrals within $10^{-32}$. The proof checks the moments directly. On the complex circle of radius five a bound $10^{10}$ gives a geometric Taylor remainder by Cauchy's estimate. Iterating the rule on the $4\times6$ panels gives error at most $4\cdot10^{-16}$ per atom.

Each $20\times20$ sum uses integer arithmetic at scale $2^{320}$. The exponential algorithm uses 128 squarings with explicit propagation of the rounding errors. Across all 9,600 node pairs the total additional error per atom is at most $1.7\cdot10^{-16}$. For the wall calculation the one-dimensional rule has uniform Bessel error $10^{-19}$ for $x\ge0.9$ and $|\ep|\le10$. We form the Taylor moments on those finite sums, with positive weights controlling the remainder. The 125 rounded entries are independently checked by reduction in Lean.

\subsection{Reciprocal gamma}
For $\re z>0$, $|z|\le10$ and $k\ge20$ the proof establishes
\[
 \frac1{\Gamma(z)}
 =\exp\!\left(-z\log k-\frac{z(z+1)}{2k}+r\right)
   \frac{\prod_{j=0}^{k}(z+j)}{k!},\qquad |r|\le1100/k^2 .
\]
The error follows by bounding successive logarithmic increments and summing to infinity. At $k=1024$ both factors in $P_\ep(10)$ satisfy the hypotheses. Fixed-point enclosures of the products, powers and exponentials complete the numerical proof.

\par\noindent\textit{Lean sources.}\enspace \code{Envelope}, \code{Rectangle}, \code{Box}, \code{Accumulate}, \code{WallQuad}, \code{EulerGamma}, \code{Phase}.

\section{Error propagation and the two orders}\label{moderror}

Table~\ref{atoms} collects the estimates needed in the error calculation.
\begin{table}[htbp]
\centering\small
\caption{Enclosures at \(s=1/2+10\ii\), uniform over the certified frequency window.}\label{atoms}\medskip
\begin{tabular}{@{}lrr@{}}
\toprule
\textbf{Quantity}&\textbf{Center}&\textbf{Radius}\\
\midrule
$I_1$ & $3.394\cdot10^{-8}\ii$ & $10^{-10}$\\
$I_2$ & $7.3\cdot10^{-9}\ii$ & $5\cdot10^{-11}$\\
$I_3$ & $0$ & $4\cdot10^{-11}$\\
$P_\ep(10)$ & $P_*=-1513684+2017311\,\ii$ & $14000$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{From the atom bounds to a noisy observation}
For $|b_2-w|\le\delta$ put $q(w)=\ii(3.394\cdot10^{-8}+7.3\cdot10^{-9}w)$. With $|b_3|\le6$, the triangle inequality and the truncation estimate give
\[
 |\mell(s)-q(w)|\le R(w,\delta)
 =471\cdot10^{-12}+5\cdot10^{-11}|w|+7.35\cdot10^{-9}\delta .
\]
Since $|P_\ep(10)|\le2540000$, the physical error bound is
\[
 \abs{\phi(10)-4P_*q(w)}\le10160000 R(w,\delta)+56000 |q(w)|.
\]
This proves Proposition~\ref{reading}. For an exact reading \(w=-1\), the bound about the forecast is \(0.0067852\). This is the remaining error allowance in the estimate when \(\delta=0\). The wall will give an interval around \(-1\), so the actual coefficient may differ from that reading. The forecast \(4P_*q(-1)=-0.21496466016-0.16129816704\,\ii\) differs from the convenient target in \eqref{disk} by less than \(0.0000417\). Adding this displacement and rounding up gives
\begin{equation}\label{targeterr}
\abs{\phi(10)+0.214932+0.161273\,\ii}
 \le 0.006827+0.074676|b_2+1|.
\end{equation}
An observation with $w=-1$ and $\delta=0.1$ gives error at most $0.0142946<0.0143$. For this eigenline the wall yields a smaller uncertainty.

\subsection{Recovering the prime interval from the wall}
Take $Y=\sqrt{35}/6$ and $x=1/6$ at site $i=2$ in Section~\ref{modwindow}. The first two sines equal $\sqrt3/2>433/500$ and the third vanishes. The tail is bounded by $T=16\cdot440^{-4}/(1-1/220)$. Since $\Bess(2Y)\ge36\cdot10^{-9}$ and $|\Bess(Y)-\Bess(2Y)|\le2.7\cdot10^{-9}$,
\[
 |b_2+1|\le\frac{2.7\cdot10^{-9}+500T/433}{36\cdot10^{-9}}<0.0888,\qquad
 0.006827+0.074676(0.0888)=0.0134582288.
\]

Inserting this value into \eqref{targeterr} gives the radius in \eqref{disk}. The center has modulus greater than \(0.268\), so the reverse triangle inequality gives \(|\phi(10)|>1/4\).

\subsection{The two orders without prime observations}
Using $w=0$, $\delta=4$ gives $|\mell(s)|\ge4.069\cdot10^{-9}$. Since $|P_\ep(10)|\ge2506000$, we have $|\phi(10)|>0.04$. At the center, let $H(z)=\Lambda(\half+z)$. The two central atoms satisfy $|I_1|\ge145\cdot10^{-9}h$, $|I_2|\le3\cdot10^{-9}h$. Bounding all other terms gives $|H(h)|\ge3\cdot10^{-7}h$. Oddness forces positive odd order. On $|z|\le3$ a cap of $15360$ applies. Order at least three would imply $|H(h)|\le15360(h/3)^3$ by the maximum principle, a contradiction. Thus the central order is one. The nonvanishing factors in Section~\ref{modmellin} transfer both orders to \(L\) and \(\phi\), completing the proof of Theorem~\ref{first}.

\par\noindent\textit{Lean sources.}\enspace \code{Boxes}, \code{Inference}, \code{Point/Modular}, \code{Raw.simple}, \code{Precision}.

\section{One sample for the order and a two-sample consistency test}\label{modratio}

The isolation hypotheses in the finite test already determine the order from the first sample. For data satisfying all the hypotheses, a passing test gives order one at \(t=0\) and zero elsewhere. The second sample checks consistency with that conclusion. A test may fail to pass. The limiting ratio in Section~\ref{modmellin} applies to arbitrary finite order, and Section~\ref{moderror} proves both specific orders directly.

\subsection{What the first sample determines}
\begin{proposition}[One sample]\label{oneorder}
Let \(F\) be entire, \(|F(z)|\le M\) on \(|z|=R\), \(0<h\le R\), and \(|a-F(h)|\le e\). Set \(L_0=|a|-e\). Then
\[
 \begin{aligned}
 L_0>M(h/R)&\quad\Longrightarrow\quad\ord_0 F=0,\\
 F\text{ odd and } L_0>M(h/R)^3&\quad\Longrightarrow\quad\ord_0 F=1.
 \end{aligned}
\]
\end{proposition}
\begin{proof}
If \(F(0)=0\), the entire quotient \(U(z)=F(z)/z\) satisfies \(|U|\le M/R\) on the disk by the maximum principle. Thus \(L_0\le |F(h)|\le M h/R\). For odd \(F\) the zero is automatic and \(U\) is even. If \(U(0)=0\), then \(U(z)/z^2\) also extends across zero. Applying the same argument gives \(L_0\le M(h/R)^3\). The strict inequality therefore gives \(U(0)\ne0\).
\end{proof}

\subsection{Specialization to the wave}
Fix \(s=\half+\ii t\) for real \(t\). Suppose \(\Lambda\) is entire, \(\Lambda(1-s)=-\Lambda(s)\) and \(\Lambda(\bar s)=\overline{\Lambda(s)}\) throughout the plane. Put \(F(z)=\Lambda(s+z)\) and assume a bound \(M\) on \(|z|=3\). For real eligible data these identities follow from Section~\ref{modmellin}, where the truncation estimate at \(N=0\) gives \(M=4E_0\). The symmetry \(F(-\bar z)=-\overline{F(z)}\) controls the variation below.
Let \(|a-F(h)|\le e\), \(|b-F(2h)|\le d\), and again write \(L_0=|a|-e\). Assume \(L_0>0\), \(d<|b|\), \(0<4h\le r\le3\), \(A>0\), \(M\le\e^A L_0\) and the isolation condition
\[
 4M(r/3)< L_0
 \quad\text{or}\quad
 t=0\ \text{ and }\ 4(M/3)(r/3)^2h<L_0 .
\]
At \(R=3\) the thresholds of Proposition~\ref{oneorder} are at most \(1/16\) and \(1/64\) of the respective left sides, since \(h/r\le1/4\). The first alternative forces order zero and excludes \(t=0\), where \(F\) is odd. The second forces order one. The nonzero multiplier in Section~\ref{modmellin} transfers these orders to the wave at \(t\). The weaker one-sample inequalities alone do not exclude other zeros throughout \(|z|<r\).

\subsection{Consistency of the measured ratio}
For the stronger isolation conditions above, define
\[
 K=\left(\frac{|a|}{|a|-e}\frac{|b|}{|b|-d}\right)^2
    \exp\!\left(16A(2h/r)^2\right),\qquad q=|b/a|^2 .
\]
If \(K<2\), then for \(m\in\mathbb N\),
\[
 q\le K4^m\ \text{ and }\ 4^m\le Kq
 \quad\Longleftrightarrow\quad m=\ord_0 F=
 \begin{cases}1 & t=0,\\ 0 & t\ne0.\end{cases}
\]

\begin{proof}
The maximum principle gives \(|F|\le M\) on the disk of radius \(3\). A zero \(\alpha\) in \(|z|<r\) costs a factor of at most
\[
 \left|\frac{3(h-\alpha)}{9-\bar\alpha h}\right|
 \le\frac{(h+r)/3}{1-hr/9}\le\frac{5r}{9}
\]
in the bound for \(|F(h)|\), by division by a disk Blaschke factor. The first isolation condition therefore excludes every zero there. In the second case \(F\) is odd, so \(F(z)/z\) is even and bounded by \(M/3\). Any zero of the quotient in the smaller disk occurs in a pair \(\pm\alpha\), counting multiplicity at the origin. The two factors give \(|F(h)|\le h(M/3)(5r/9)^2<L_0\), again impossible.

Write \(F(z)=z^m U(z)\) for the true order \(m\). Thus \(U\) is zero-free on \(|z|<r\), and the maximum principle gives
\[
 \sup_{|z|<r}|U(z)|\le M/r^m\le\e^A |U(h)|.
\]
Choose a holomorphic logarithm \(\ell\) of \(U\) on this disk and form
\(G(z)=\ell(z)+\ell(-z)-\ell(h)-\ell(-h)\).
The symmetry gives \(|U(-x)|=|U(x)|\) for real \(x\), hence \(\re G\le2A\).
The function \(G/(4A-G)\) has modulus at most one and vanishes at \(\pm h\).
Dividing by the two disk factors of radius \(r\) bounds its modulus at \(2h\) by
\(3(h/r)^2/(1-4(h/r)^4)\le(2h/r)^2\).
Since \(2h/r\le1/2\), this implies
\[
 \left|\log\frac{|U(2h)|^2}{|U(h)|^2}\right|
 =|\re G(2h)|\le 16A(2h/r)^2.
\]
The two observation disks change the squared ratio by at most the prefactor in \(K\) in either direction. This gives both inequalities. Intervals \([4^m/K,K4^m]\) for successive integers are disjoint when \(K<2\), proving the converse.
\end{proof}

For partial prime tables valid prime intervals, the real normalized trace with its growth and inversion laws, and the Hecke relations give the error bounds in \code{PartialTable.wave} and \code{PartialTable.read}. The one-sample estimates themselves use no Hecke relations. The file \code{finite/OrderScope.lean} proves Proposition~\ref{oneorder} in \code{one\_sample\_nonvanishing} and \code{one\_sample\_simple}. It then proves the wave specialization in \code{Completed.order\_from\_first} and the exact range of the ratio test in \code{Passed.fits\_iff\_order}.

\section{Comparison with earlier work and verification}\label{modverify}

\subsection{What the one-prime result adds}

Booker, Strömbergsson and Venkatesh~\cite[Secs.~2--3 and Table~1]{BSV} describe Hejhal's algorithm and certify the first ten Laplace eigenvalues to much higher precision. Further rigorous computations include squarefree levels \cite{SH} and a database of certified Maass forms \cite{LowryDuda}. Cansizoglu~\cite{OC} gives interval certificates for a geometric study of the odd modular billiard. Booker and Then~\cite[Theorem~8.2]{BT} establish critical-line location and simplicity to height \(30{,}000\) for the specified level-one forms with spectral parameter up to \(178\). The two orders here provide checks against these earlier results.

Farmer and Ryan~\cite{FR} study the evaluation of \(L\)-functions from sparse coefficient data. Here the weighted wall calculation supplies the precision needed for a particular mode. Inequality~\eqref{stability} then propagates a complex observation error all the way to a physical amplitude in a specified normalization. No coefficient database is needed for \eqref{disk}.

The small tail here reflects the location of this frequency. For \(y\ge1\), the arguments \(2\pi n y\) for \(n\ge2\) already exceed the turning point \(\ep\) of the imaginary-order Bessel equation in logarithmic coordinates. Higher harmonics decay rapidly on the integration interval. The quantitative estimates in Sections~\ref{modnum} and~\ref{moderror} apply to this window. At larger frequencies more harmonics may contribute appreciably.

The inverse problem of De Clerck, Hartnoll and Yang~\cite[Sec.~6]{DHY} motivates this calculation. We use a single odd eigenform. Higher-dimensional linear combinations require separate analysis. The estimates in Section~\ref{modmellin} truncate integrated Fourier terms. They establish no critical-line convergence assertion for a raw Euler product. For related questions see Conrad~\cite[Sec.~5]{Conrad} and Sheth~\cite[Theorem~3.2]{Sheth}. Huang and Spinelli~\cite[Theorems~1--2]{HS} consider a regularized product for holomorphic forms.

\subsection{One certificate for the same witnesses}

The Lean entry point in \code{finite/Point/Modular.lean} is
\begin{quote}\small\ttfamily
ModularTrial.Box.ClassicalMode.Orbit.Smooth.first\_mode\_certificate
\end{quote}
It takes no arguments and constructs \(\lambda,u,b,L\) together with a proof of \code{FirstModeCertificate} for that quadruple. The certificate fixes a representative \(u\) spanning the line. Its uniqueness assertions concern the normalized coefficients and the entire continuation. The \code{reconstruction} and \code{stability} fields refer to these same data. The proof \code{Model.estimates} obtains the coefficient bound from the wall and uses it in the \code{amplitude} field. The \code{analytic} field gives the lower bound and the four orders.

The project ran a separate clean Linux replay with Lean 4.36.0. It checked 138 modules, comprising 23 parent modules, 19 finite-estimate modules, 11 generated modules for the count, 83 for the pointwise result, and \code{Sharp} and \code{SharpAudit}. The latter checks the earlier statements \code{modular\_at\_ten} and \code{modular\_at\_ten\_sharp} as consequences of the same certificate. The 496 named axiom reports across the full run agreed with the local run.

The additional module \code{OrderScope} imports \code{Finite.Certificate} separately. We rebuilt its 42 prerequisites and replayed the module locally from the revised archive. The 138 earlier inputs, including the generated files, match their Linux digests. Together the two records cover the 139 targets and 500 named queries of the current driver. The only reported axioms were \code{propext}, \code{Classical.choice} and \code{Quot.sound}.

\subsection{A separate interval calculation}

A separate interval calculation uses Arb's complex Bessel and reciprocal gamma functions and adaptive integration. It uses the same spectral window, coefficient growth and wall equation, but evaluates the first four Mellin terms with a different rule. For \(r,s\) real and \(x>0\), the integral for the Bessel function and \(\cosh v\ge1+v^2/2\) give
\[
 |K_{\ii r}(x)|\le \e^{-x}\sqrt{\pi/(2x)},\qquad
 |K_{\ii r}(x)-K_{\ii s}(x)|\le |r-s|\e^{-x}/x.
\]
The second bound follows by integrating the majorant \( |r-s|v\e^{-x(1+v^2/2)}\). It controls the frequency error when evaluating at the center of the window. At 112 and 160 bits, with integration endpoints \(6\) and \(8\) respectively, both runs gave \(|b_2+1|<0.06862\) and, rounding outwards,
\[
 \re\phi(10)\in[-0.21224,-0.20957],\qquad
 \operatorname{Im}\phi(10)\in[-0.15925,-0.15725].
\]
The unrounded enclosures give distance below \(0.00670\) to the fixed target near the forecast for \(-1\). The target lies outside this rectangle. This cross-check of Sections~\ref{modnum} and~\ref{moderror} relies on interval software and the tail estimates in \code{finite/Sharp.md}. It takes the wall relation, normalization, growth bound and spectral window as inputs. The variational count and the window require their own proofs. Lean establishes \eqref{disk} independently of Arb.

\subsection{Data and code availability}

The \href{https://github.com/xangma/lean-preprints/tree/f0dbf1570a8d0745e18c38d83575412f6c1be5e1/modular-billiard}{Lean sources and replay guide} include the parent modules and the scripts for all 139 replay targets. Follow \code{finite/Point.md} with Lean 4.36.0 and the pinned Mathlib checkout. Run \code{python3 -B finite/sharp\_check.py} with the package directory and \code{Parent} as its arguments. For the separate interval calculation run \code{python3 -B finite/independent\_disk.py} with \code{python-flint} 0.9.0.

\Needspace{13\baselineskip}
\section*{Research methods and disclosures}
\noindent\textbf{Use of AI tools.} GPT-6.3 Astra helped prepare this edition. We used OpenAI Codex to develop the arguments for the wall estimates and the propagation of coefficient errors to the amplitude, write and revise Lean proofs and verification scripts, search the literature, and draft and edit the text. Codex agents and Gemini reviewed earlier drafts. Later reviews used Claude Opus (final report by 5.6) and Gemini Neon via AgY, with selected sources and logs. We used Codex to check the suggestions and revise the work. Xan Morice-Atkinson prompted the models and coordinated the work. These reviews were automated. No part of the paper has been checked and understood by a human. Lean verifies the certificate in Section~8.2. The interval calculation in Section~8.3 provides a separate numerical comparison. Interpreting the physical model and relating the formal statements to the exposition require mathematical judgment.

\noindent\textbf{Proof record.} The formal sources correspond to revision \code{baa8db746270}. The SHA-256 digest of the original \code{Modular.zip} begins with \code{c9e37e4209943290}. The public tree omits the superseded numerical note and preserves the Lean files.

\begingroup
\small\raggedright
\phantomsection
\pdfbookmark[1]{References}{references}
\bibliographystyle{unsrt}
\bibliography{ref}
\endgroup
\end{document}